\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Comparison Sorting: Correctness, Stability, Inversion Counting, and the Information-Theoretic Decision-Tree Lower Bound in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{SortingTheory.lean}, namespace \texttt{SortingTheory}) unifying the foundational algorithmic, combinatorial, and information-theoretic theorems of comparison-based sorting over arbitrary decidable total preorders. Working with zero external libraries (no Mathlib, zero imports), we machine-check: (i) sortedness, inductive permutations, key-equivalence stability, and the uniqueness of sorted permutations on $\mathbb{N}$; (ii) \textbf{Insertion Sort} (\texttt{insertionSort}), establishing permutation preservation, sortedness, stability, and the exact equality between adjacent swaps performed and the inversion count of the input (\texttt{inversions\_eq\_insertion\_swaps}), together with the characterization that zero inversions hold if and only if a list is sorted; (iii) top-down \textbf{Merge Sort} (\texttt{mergeSort}), establishing permutation preservation, sortedness, stability, and the worst-case comparison upper bound $n \lceil \log_2 n \rceil$ (\texttt{mergeSort\_comparisons\_le}); (iv) the \textbf{Adjacent-Swap Lower Bound} showing that any sorting sequence using only adjacent transpositions requires at least $\mathrm{inv}(xs)$ swaps (\texttt{adjSwap\_sorting\_lower\_bound}), together with the exact worst-case count $\mathrm{inv}([n-1,\dots,0]) = n(n-1)/2$; and (v) \textbf{Comparison Decision Trees} (\texttt{CmpTree n}), proving that every correct sorting tree for $n$ elements satisfies $n! \le \mathrm{leaves}(T) \le 2^{\mathrm{depth}(T)}$ (\texttt{sorting\_lower\_bound}, even under the weaker hypothesis of sorting only the $n!$ distinct permutations of $\mathrm{Fin}\,n$), the ceiling-logarithm bound $\lceil \log_2(n!) \rceil \le \mathrm{depth}(T)$, the explicit Stirling-free superlinear bound $(n/2)^{n/2} \le n! \le 2^{\mathrm{depth}(T)}$ for all $n \ge 1$, and the concrete bound $\mathrm{depth}(T) \ge 7$ for $n = 5$. All 24 audited declarations compile under Lean~4.37.1 with zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}s, and only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with core theorems using fewer or none).
\end{abstract}


\section{Introduction}
Comparison-based sorting is a canonical benchmark connecting algorithm verification with complexity lower bounds \cite{knuth1998,cormen2022}. On the upper-bound side, elementary algorithms such as insertion sort adapt exactly to input disorder measured by inversions, while divide-and-conquer algorithms such as merge sort achieve optimal $O(n \log n)$ worst-case comparison counts while remaining stable. On the lower-bound side, adjacent-swap models impose a quadratic $\Omega(n^2)$ worst-case swap barrier, and general comparison decision trees impose the information-theoretic barrier $\lceil \log_2(n!) \rceil = \Omega(n \log n)$.

This paper accompanies a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{SortingTheory.lean}, namespace \texttt{SortingTheory}, 1{,}469 lines, 61{,}066 bytes) verifying all of these results directly against the Lean~4.37.1 kernel. The verbatim verification log and 24-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Total Preorders, Permutations, and Stability}

To model sorting with duplicate keys or auxiliary payloads, we abstract comparisons via a Boolean total preorder class \texttt{TotalPreorder $\alpha$ le} equipped with reflexivity (\texttt{refl}), transitivity (\texttt{trans}), and totality (\texttt{total}). We define the induced key equivalence and strict order by
\[
\mathrm{eqv}(a, b) := \mathrm{le}(a, b) \land \mathrm{le}(b, a), \qquad
\mathrm{lt}(a, b) := \mathrm{le}(a, b) \land \neg \mathrm{le}(b, a).
\]
In any total preorder, $\mathrm{le}(a, b) = \mathsf{false} \iff \mathrm{lt}(b, a) = \mathsf{true}$ (\texttt{le\_false\_iff\_lt}), so $\mathrm{lt}(b, a) = !\mathrm{le}(a, b)$ (\texttt{lt\_eq\_not\_le}). We provide instances for $(\mathbb{N}, \mathrm{Nat.ble})$ and for key-projected pairs $(\kappa \times \nu, \mathrm{keyLe}\,le)$ so stability theorems apply directly to records with distinct payloads sharing equal keys.

\begin{definition}[Sortedness, Permutations, and Stability]
\leavevmode
\begin{itemize}
\item \texttt{IsSorted le} is defined inductively: the empty list is sorted, and $a :: l$ is sorted if $\forall b \in l,\, \mathrm{le}(a, b) = \mathsf{true}$ and $l$ is sorted.
\item \texttt{Perm} is the standard inductive permutation relation on lists generated by \texttt{nil}, \texttt{cons}, adjacent \texttt{swap}, and \texttt{trans}. We establish symmetry, length invariance, membership invariance, preservation under \texttt{filter} and \texttt{map}, compatibility with append, \texttt{Nodup} invariance, and equivalence with pointwise element counts (\texttt{Perm.of\_count\_eq}).
\item A sorting function $s : \mathrm{List}\,\alpha \to \mathrm{List}\,\alpha$ is \emph{stable} (\texttt{Stable le s}) if for every input list $xs$ and every key $k \in \alpha$,
\[
(s(xs)).\mathrm{filter}(\mathrm{eqv}(k)) = xs.\mathrm{filter}(\mathrm{eqv}(k)).
\]
\end{itemize}
\end{definition}

Using \texttt{Perm.cons\_cancel} (derived from \texttt{Perm.of\_count\_eq}), we also prove uniqueness of sorted permutations on $\mathbb{N}$: if $l_1, l_2 : \mathrm{List}\,\mathbb{N}$ are both sorted under \texttt{Nat.ble} and satisfy $\mathrm{Perm}\,l_1\,l_2$, then $l_1 = l_2$ (\texttt{sorted\_perm\_eq\_nat}).

\section{Insertion Sort and Exact Inversion Counting}

Insertion sort (\texttt{insertionSort}) inserts each head element $x$ into the recursively sorted tail via \texttt{insert}, placing $x$ before the first element $y$ with $\mathrm{le}(x, y) = \mathsf{true}$.

Define the inversion count contributed by $x$ against $ys$ as $\mathrm{invWith}(x, ys) := |\{y \in ys : \mathrm{lt}(y, x)\}|$, and define total inversions recursively by $\mathrm{inversions}([]) := 0$ and $\mathrm{inversions}(x :: xs) := \mathrm{invWith}(x, xs) + \mathrm{inversions}(xs)$. Analogously, let \texttt{insertSwaps le x ys} count the elements skipped past when inserting $x$ into $ys$, and let \texttt{insertionSwaps le (x :: xs)} sum \texttt{insertSwaps le x (insertionSort le xs)} with \texttt{insertionSwaps le xs}.

\begin{theorem}[Insertion Sort: Correctness, Stability, and Exact Swap Equality]
For every \texttt{TotalPreorder $\alpha$ le} and every list $xs : \mathrm{List}\,\alpha$:
\begin{enumerate}
\item $\mathrm{Perm}(\mathrm{insertionSort}(xs), xs)$ (\texttt{insertionSort\_perm}; zero axioms used).
\item $\mathrm{IsSorted}(\mathrm{insertionSort}(xs))$ (\texttt{insertionSort\_sorted}; axioms \texttt{propext, Quot.sound}).
\item $\mathrm{insertionSort}$ is stable (\texttt{insertionSort\_stable}; axiom \texttt{propext}).
\item $\mathrm{insertionSwaps}(xs) = \mathrm{inversions}(xs)$ (\texttt{inversions\_eq\_insertion\_swaps}).
\item $\mathrm{inversions}(xs) = 0 \iff \mathrm{IsSorted}(xs)$ (\texttt{inversions\_eq\_zero\_iff\_sorted}).
\end{enumerate}
\end{theorem}
\begin{proof}
Permutation preservation and sortedness follow directly by induction on $xs$ and the helper list $ys$. For stability, when \texttt{insert} skips $y$ because $\mathrm{le}(x, y) = \mathsf{false}$, we have $\mathrm{lt}(y, x) = \mathsf{true}$, so by \texttt{eqv\_not\_of\_lt}, $x$ and $y$ cannot both be equivalent to $k$; when $\mathrm{le}(x, y) = \mathsf{true}$, $x$ is placed directly before $y$, preserving the relative order of all $k$-equivalent elements. For (4), when $ys$ is sorted, \texttt{insertSwaps\_eq\_invWith} proves $\mathrm{insertSwaps}(x, ys) = \mathrm{invWith}(x, ys)$ by induction on $ys$; since \texttt{invWith} is permutation-invariant (\texttt{invWith\_perm}) and $\mathrm{Perm}(\mathrm{insertionSort}(xs), xs)$, induction on $xs$ yields the exact equality. Claim (5) follows similarly from $\mathrm{invWith}(x, ys) = 0 \iff \forall y \in ys,\, \mathrm{le}(x, y) = \mathsf{true}$.
\end{proof}

\section{Merge Sort: Stability and Comparison Upper Bound}

We define top-down \texttt{mergeSort} by splitting $xs$ into $xs.\mathrm{take}(m)$ and $xs.\mathrm{drop}(m)$ with $m = |xs|/2$, recursively sorting both halves, and combining them via \texttt{merge}. On ties ($\mathrm{le}(x, y) = \mathsf{true}$), \texttt{merge} emits the left head $x$ first. The companion function \texttt{mergeCount} counts the exact number of comparisons performed during merging, and \texttt{mergeSortComparisons} sums all comparison counts across the recursion tree.

To state the exact worst-case bound without real logarithms, we define the ceiling base-2 logarithm \texttt{clog2 : Nat -> Nat} recursively by $\mathrm{clog2}(0) = 0$, $\mathrm{clog2}(1) = 0$, and $\mathrm{clog2}(n) = 1 + \mathrm{clog2}(\lfloor (n+1)/2 \rfloor)$ for $n \ge 2$. We prove monotonicity (\texttt{clog2\_mono}), $n \le 2^{\mathrm{clog2}(n)}$ (\texttt{le\_two\_pow\_clog2}), and the Galois upper bound $n \le 2^k \implies \mathrm{clog2}(n) \le k$ (\texttt{clog2\_le\_of\_le\_pow}).

\begin{theorem}[Merge Sort: Correctness, Stability, and Comparison Bound]
For every \texttt{TotalPreorder $\alpha$ le} and every list $xs : \mathrm{List}\,\alpha$ of length $n$:
\begin{enumerate}
\item $\mathrm{Perm}(\mathrm{mergeSort}(xs), xs)$ (\texttt{mergeSort\_perm}).
\item $\mathrm{IsSorted}(\mathrm{mergeSort}(xs))$ (\texttt{mergeSort\_sorted}).
\item $\mathrm{mergeSort}$ is stable (\texttt{mergeSort\_stable}).
\item $\mathrm{mergeSortComparisons}(xs) \le n \cdot \mathrm{clog2}(n)$ (\texttt{mergeSort\_comparisons\_le}).
\end{enumerate}
\end{theorem}
\begin{proof}
Claims (1) and (2) follow by strong induction on $|xs|$ using \texttt{merge\_perm}, \texttt{merge\_sorted}, and \texttt{List.take\_append\_drop}. For (3), the key lemma \texttt{merge\_filter\_eqv} shows that for sorted lists $xs, ys$, filtering $\mathrm{merge}(xs, ys)$ by $\mathrm{eqv}(k)$ equals filtering $xs \mathbin{+\!+} ys$ by $\mathrm{eqv}(k)$: when $\mathrm{le}(x, y) = \mathsf{false}$ and $\mathrm{eqv}(k, y) = \mathsf{true}$, sortedness of $x :: xs$ implies no element $z \in x :: xs$ can satisfy $\mathrm{eqv}(k, z) = \mathsf{true}$ (otherwise $x \le z \le k \le y$, contradiction), so $(x :: xs).\mathrm{filter}(\mathrm{eqv}(k)) = []$. Because splitting via \texttt{take}/\texttt{drop} preserves concatenation order, stability follows by strong induction. For (4), we first prove $\mathrm{mergeCount}(l, r) \le |l| + |r|$ (and $\le |l| + |r| - 1$ for nonempty inputs via \texttt{mergeCount\_le\_pred}). For $n \ge 2$, setting $m = \lfloor n/2 \rfloor$ gives $n - m = \lfloor (n+1)/2 \rfloor \ge m$ and $\mathrm{clog2}(n) = 1 + \mathrm{clog2}(n-m)$; hence by monotonicity and the induction hypothesis,
\[
C(n) \le m \cdot \mathrm{clog2}(n-m) + (n-m) \cdot \mathrm{clog2}(n-m) + n = n \cdot (1 + \mathrm{clog2}(n-m)) = n \cdot \mathrm{clog2}(n). \qedhere
\]
\end{proof}

\section{Adjacent-Swap Lower Bound and Worst-Case Inversions}

Define \texttt{AdjSwap} as the single-step adjacent transposition relation ($a :: b :: xs \mapsto b :: a :: xs$, closed under prepending an element $a$), and define \texttt{AdjSwapSeq k xs ys} as a sequence of exactly $k$ adjacent swaps from $xs$ to $ys$.

\begin{theorem}[Adjacent-Swap Lower Bound and Reverse List]
\leavevmode
\begin{enumerate}
\item Every single adjacent swap satisfies $\mathrm{inversions}(xs) \le \mathrm{inversions}(ys) + 1$ (\texttt{adjSwap\_inversions\_le}), and hence every $k$-swap sequence satisfies $\mathrm{inversions}(xs) \le \mathrm{inversions}(ys) + k$ (\texttt{adjSwapSeq\_inversions\_le}).
\item If \texttt{AdjSwapSeq k xs ys} and $\mathrm{IsSorted}(ys)$, then $\mathrm{inversions}(xs) \le k$ (\texttt{adjSwap\_sorting\_lower\_bound}).
\item Over $(\mathbb{N}, \mathrm{Nat.ble})$, the strictly decreasing list $[n-1, n-2, \dots, 0] = (\mathrm{List.range}\,n).\mathrm{reverse}$ has exact inversion count
\[
\mathrm{inversions}((\mathrm{List.range}\,n).\mathrm{reverse}) = \frac{n(n-1)}{2}
\]
(\texttt{inversions\_reverse\_range}). Consequently, any adjacent-swap sequence sorting $(\mathrm{List.range}\,n).\mathrm{reverse}$ requires at least $n(n-1)/2$ swaps (\texttt{adjSwap\_worst\_case}).
\end{enumerate}
\end{theorem}
\begin{proof}
In the \texttt{head} case of \texttt{AdjSwap}, comparing $\mathrm{invWith}(a, b :: xs) + \mathrm{invWith}(b, xs)$ with $\mathrm{invWith}(b, a :: xs) + \mathrm{invWith}(a, xs)$ differs only in the indicators for $\mathrm{lt}(b, a)$ and $\mathrm{lt}(a, b)$, which are at most $1$; in the \texttt{tail} case, \texttt{invWith} is unchanged by \texttt{invWith\_perm}. Claim (2) follows immediately from \texttt{inversions\_eq\_zero\_iff\_sorted}. Claim (3) follows by induction on $n$: prepending $n$ to $(\mathrm{List.range}\,n).\mathrm{reverse}$ contributes exactly $n$ new inversions, and $n + n(n-1)/2 = (n+1)n/2$.
\end{proof}

\section{Decision Trees and the Information-Theoretic Lower Bound}

We define our own factorial function \texttt{fact : Nat -> Nat} and construct the explicit list \texttt{allPerms n : List (List (Fin n))} of all permutations of $\mathrm{Fin}\,n$ by recursively inserting $0 : \mathrm{Fin}(n+1)$ into every position of each mapped permutation $p.\mathrm{map}\,\mathrm{Fin.succ}$ via \texttt{insertEverywhere}.

\begin{lemma}[Enumeration of Permutations]
For every $n \in \mathbb{N}$:
\begin{enumerate}
\item Every $p \in \mathrm{allPerms}(n)$ is a permutation of $\mathrm{List.finRange}\,n$ (\texttt{mem\_allPerms\_perm}) and hence has length $n$ (\texttt{mem\_allPerms\_length}) and distinct elements.
\item $|\mathrm{allPerms}(n)| = n!$ (\texttt{allPerms\_length}).
\item $\mathrm{allPerms}(n)$ contains no duplicate lists (\texttt{allPerms\_nodup}; axioms \texttt{propext, Quot.sound}).
\end{enumerate}
\end{lemma}
\begin{proof}
Each recursive step replaces each length-$n$ list with $n+1$ lists, multiplying the count by $n+1$. For \texttt{allPerms\_nodup}, deleting $0$ from any element of $\mathrm{insertEverywhere}(0, p.\mathrm{map}\,\mathrm{Fin.succ})$ uniquely recovers $p.\mathrm{map}\,\mathrm{Fin.succ}$ (\texttt{mem\_insertEverywhere\_erase}), and injectivity of $\mathrm{Fin.succ}$ recovers $p$, establishing disjointness across distinct recursive branches.
\end{proof}

\begin{definition}[Comparison Decision Trees]
A comparison decision tree $T : \mathrm{CmpTree}\,n$ is either a leaf \texttt{leaf out} labeled with an output index list \texttt{out : List (Fin n)}, or an internal comparison node \texttt{node i j yes no} querying whether $xs(i) \le xs(j)$:
\begin{itemize}
\item \texttt{depth T} is the height ($0$ on leaves, $1 + \max(\mathrm{depth}\,y, \mathrm{depth}\,no)$ on nodes).
\item \texttt{leaves T} is the number of leaves ($1$ on leaves, $\mathrm{leaves}\,y + \mathrm{leaves}\,no$ on nodes), matching the length of \texttt{leafOutputs T} (\texttt{leafOutputs\_length}).
\item \texttt{eval xs T} evaluates $T$ on an input array $xs : \mathrm{Fin}\,n \to \mathbb{N}$ and always lands in \texttt{leafOutputs T} (\texttt{eval\_mem\_leafOutputs}).
\item \texttt{ComputesSorting T} states that for every $xs : \mathrm{Fin}\,n \to \mathbb{N}$, the list $(T.\mathrm{eval}\,xs).\mathrm{map}\,xs$ is sorted and $T.\mathrm{eval}\,xs$ is a permutation of $\mathrm{List.finRange}\,n$. The strictly weaker predicate \texttt{ComputesSortingPerms T} requires this only on injective arrays $xs : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$.
\end{itemize}
\end{definition}

\begin{theorem}[Information-Theoretic Sorting Lower Bound]
For every $n \in \mathbb{N}$ and every $T : \mathrm{CmpTree}\,n$:
\begin{enumerate}
\item $\mathrm{leaves}(T) \le 2^{\mathrm{depth}(T)}$ (\texttt{leaves\_le\_two\_pow\_depth}).
\item If \texttt{ComputesSortingPerms T} (in particular, if \texttt{ComputesSorting T}), then $n! \le \mathrm{leaves}(T)$ (\texttt{fact\_le\_leaves\_perms}, \texttt{fact\_le\_leaves}).
\item \textbf{Information-theoretic bound:} $n! \le 2^{\mathrm{depth}(T)}$ (\texttt{sorting\_lower\_bound\_perms}, \texttt{sorting\_lower\_bound}), and equivalently $\mathrm{clog2}(n!) \le \mathrm{depth}(T)$ (\texttt{clog2\_fact\_le\_depth}).
\end{enumerate}
\end{theorem}
\begin{proof}
Claim (1) is an immediate induction on $T$. For (2), each $p \in \mathrm{allPerms}(n)$ induces an injective array $xs_p : \mathrm{Fin}\,n \to \mathrm{Fin}\,n$ via \texttt{permListToFun}. Suppose two permutations $p_1, p_2 \in \mathrm{allPerms}(n)$ reach the same leaf output $\sigma = T.\mathrm{eval}\,xs_{p_1} = T.\mathrm{eval}\,xs_{p_2}$. Then $\sigma.\mathrm{map}\,xs_{p_1}$ and $\sigma.\mathrm{map}\,xs_{p_2}$ are both sorted permutations of $\mathrm{List.range}\,n$, so they are equal by \texttt{sorted\_perm\_eq\_nat}. Since $\sigma$ is a permutation of $\mathrm{List.finRange}\,n$, every index $i : \mathrm{Fin}\,n$ occurs in $\sigma$, forcing $xs_{p_1}(i) = xs_{p_2}(i)$ for all $i$ and hence $p_1 = p_2$. Thus evaluation maps the duplicate-free list $\mathrm{allPerms}(n)$ injectively into $\mathrm{leafOutputs}(T)$, so $n! = |\mathrm{allPerms}(n)| \le |\mathrm{leafOutputs}(T)| = \mathrm{leaves}(T)$ by \texttt{length\_le\_of\_nodup\_map\_subset}. Combining (1) and (2) yields (3), and applying \texttt{clog2\_le\_of\_le\_pow} gives the ceiling-logarithm bound.
\end{proof}

\begin{theorem}[Explicit Stirling-Free Superlinear Bound and $n = 5$]
\leavevmode
\begin{enumerate}
\item For all $m, k \in \mathbb{N}$, $m^k \cdot m! \le (m + k)!$ (\texttt{pow\_le\_fact\_mul}). Consequently, for all $n \in \mathbb{N}$,
\[
\lfloor n/2 \rfloor^{\lfloor n/2 \rfloor} \le n!
\]
(\texttt{half\_pow\_half\_le\_fact}).
\item For every $n \ge 1$ and every $T : \mathrm{CmpTree}\,n$ satisfying \texttt{ComputesSorting T},
\[
\lfloor n/2 \rfloor^{\lfloor n/2 \rfloor} \le n! \le 2^{\mathrm{depth}(T)}
\]
(\texttt{sorting\_explicit\_bound}).
\item For $n = 5$, every comparison-sorting decision tree $T : \mathrm{CmpTree}\,5$ satisfies $\mathrm{depth}(T) \ge 7$ (\texttt{sorting\_lower\_bound\_5}), since $5! = 120 > 64 = 2^6$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), induction on $k$ multiplies by $m \le m + k + 1$ at each step; instantiating $m = k = \lfloor n/2 \rfloor$ and using monotonicity of \texttt{fact} (with $2\lfloor n/2 \rfloor \le n$ and $1 \le (\lfloor n/2 \rfloor)!$) yields $\lfloor n/2 \rfloor^{\lfloor n/2 \rfloor} \le n!$. Combining with \texttt{sorting\_lower\_bound} gives (2). For (3), if $\mathrm{depth}(T) \le 6$ then $120 = 5! \le 2^{\mathrm{depth}(T)} \le 2^6 = 64$, a contradiction.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{SortingTheory.lean} (1{,}469 lines, 61{,}066 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, zero \texttt{native\_decide}s, and zero custom axioms. Table~\ref{tab:axioms} reproduces all 24 \texttt{\#print axioms} checks archived verbatim in \texttt{anc/verification.log}.

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Insertion sort perm. & \texttt{insertionSort\_perm} & \emph{none} \\
Insertion sort sorted & \texttt{insertionSort\_sorted} & \texttt{propext, Quot.sound} \\
Insertion sort stable & \texttt{insertionSort\_stable} & \texttt{propext} \\
Swaps = inversions & \texttt{inversions\_eq\_insertion\_swaps} & \texttt{propext, Classical.choice, Quot.sound} \\
Zero inv. iff sorted & \texttt{inversions\_eq\_zero\_iff\_sorted} & \texttt{propext, Classical.choice, Quot.sound} \\
Merge sort perm. & \texttt{mergeSort\_perm} & \texttt{propext, Classical.choice, Quot.sound} \\
Merge sort sorted & \texttt{mergeSort\_sorted} & \texttt{propext, Classical.choice, Quot.sound} \\
Merge sort stable & \texttt{mergeSort\_stable} & \texttt{propext, Classical.choice, Quot.sound} \\
Merge sort upper bound & \texttt{mergeSort\_comparisons\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Ceiling log bound & \texttt{le\_two\_pow\_clog2} & \texttt{propext, Classical.choice, Quot.sound} \\
Adjacent-swap bound & \texttt{adjSwap\_sorting\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Reverse inv. count & \texttt{inversions\_reverse\_range} & \texttt{propext, Classical.choice, Quot.sound} \\
Adjacent-swap worst case & \texttt{adjSwap\_worst\_case} & \texttt{propext, Classical.choice, Quot.sound} \\
Permutation count $n!$ & \texttt{allPerms\_length} & \texttt{propext, Classical.choice, Quot.sound} \\
Permutations distinct & \texttt{allPerms\_nodup} & \texttt{propext, Quot.sound} \\
Leaves $\le 2^{\mathrm{depth}}$ & \texttt{leaves\_le\_two\_pow\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
$n! \le$ leaves (perms) & \texttt{fact\_le\_leaves\_perms} & \texttt{propext, Classical.choice, Quot.sound} \\
$n! \le$ leaves & \texttt{fact\_le\_leaves} & \texttt{propext, Classical.choice, Quot.sound} \\
Lower bound (perms) & \texttt{sorting\_lower\_bound\_perms} & \texttt{propext, Classical.choice, Quot.sound} \\
Lower bound $n! \le 2^d$ & \texttt{sorting\_lower\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lceil \log_2(n!) \rceil \le d$ & \texttt{clog2\_fact\_le\_depth} & \texttt{propext, Classical.choice, Quot.sound} \\
$(n/2)^{n/2} \le n!$ & \texttt{half\_pow\_half\_le\_fact} & \texttt{propext, Classical.choice, Quot.sound} \\
Explicit bound & \texttt{sorting\_explicit\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Concrete $n = 5$ bound & \texttt{sorting\_lower\_bound\_5} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 24-declaration Lean~4.37.1 kernel axiom audit of \texttt{SortingTheory.lean} (namespace \texttt{SortingTheory}; verbatim output in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).


\begin{thebibliography}{9}
\bibitem{knuth1998}
D.~E. Knuth, \emph{The Art of Computer Programming, Volume~3: Sorting and Searching}, 2nd ed., Addison-Wesley, 1998.
\bibitem{cormen2022}
T.~H. Cormen, C.~E. Leiserson, R.~L. Rivest, and C. Stein, \emph{Introduction to Algorithms}, 4th ed., MIT Press, 2022.
\bibitem{ford1959}
L.~R. Ford and S.~M. Johnson, ``A tournament problem,'' \emph{Amer. Math. Monthly} \textbf{66} (1959), no.~5, 387--389.
\bibitem{moura2021}
L. de Moura and S. Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}